\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,longtable,array,calc}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{classblue}{HTML}{0072B2}
\definecolor{classorange}{HTML}{D55E00}
\definecolor{classgreen}{HTML}{007F5F}
\tikzset{vertex/.style={circle,draw,fill=white,inner sep=1.4pt,minimum size=5mm},
  every node/.style={font=\small}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universality of double-critical graphs: a disproof of the Erdős–Lovász Tihany conjecture},pdfauthor={Obinna Okechukwu},
  pdfsubject={Double-critical graphs and the Erdős–Lovász Tihany conjecture},
  pdfkeywords={Double-critical graphs, chromatic number, induced subgraphs, Erdős–Lovász Tihany conjecture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Universality of double-critical graphs: a disproof of the Erdős–Lovász Tihany conjecture}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle

\begin{abstract}

The double-critical graph conjecture of Erdős and Lovász asserts that every connected double-critical graph is complete. We construct noncomplete double-critical graphs for every sufficiently large chromatic number, disproving the conjecture. For every \(k\ge 10\cdot2^{100}\cdot3^{95}+1\), our examples are connected \(k\)-chromatic graphs in which deleting the ends of any edge saves two colors. This disproves the Erdős--Lovász Tihany conjecture (Erdős Problem 628), already in the \((2,k-1)\) case. Our conclusion conflicts with the affirmative assertion of Dharmarajan and Ramachandran. Both main theorem statements were formally verified in Lean using the revised construction. The counterexamples arise from a universality theorem. Given a finite graph \(H\), choose a family of cliques closed under subsets and containing every singleton. We embed \(H\) as an induced subgraph of a double-critical graph so that deleting any set \(X\) of its vertices saves the smaller of \(\chi(H[X])\) and one plus the largest size of a chosen clique in \(X\). The proof separates the two terms. A family of partitions realizes the chosen clique sizes as chromatic losses. One additional stable set then increases every loss by one wherever the chromatic bound allows it. The same operation makes all edges double-critical, including the edges it creates.

\end{abstract}



\section{Introduction}\label{introduction}

When can two adjacent vertices each have a color to themselves in an optimal coloring? Exactly when deleting them saves two colors. One implication follows by removing the two classes, the other by restoring the vertices in fresh colors.

Call such an edge \emph{double-critical}. A connected graph is \emph{double-critical} if all its edges are. If the same coloring worked for every edge, every vertex would have its own color and the graph would be complete. The double-critical graph conjecture asks whether completeness still follows when the coloring may depend on the edge.

\begin{theorem}\label{stmt:1.1}

For every integer \(k\ge k_\star\), where

\[
k_\star=10\cdot 2^{100}\cdot 3^{95}+1<2^{254},
\]

there is a connected noncomplete double-critical graph of chromatic number \(k\). At \(k_\star\) we can choose a graph without a universal vertex, and at \(k_\star+1\) one with exactly one universal vertex.

\end{theorem}

The freedom to change the coloring extends well beyond pairs. Graphs here are finite and simple. A stable set contains no edge. A coloring is a partition into nonempty stable sets, and \(\chi(\varnothing)=0\). For \(X\subseteq V(G)\) define its \emph{loss} by

\[
d_G(X)=\chi(G)-\chi(G-X).
\]

Coloring \(X\) separately gives the bound

\[
0\le d_G(X)\le\chi(G[X]). \tag{1}
\]

\begin{theorem}[Universality]\label{stmt:1.2}

Let \(H\) be a nonempty finite graph and \(\mathcal K\) a family of its cliques, closed under subsets and containing every singleton. Write

\[
r(X)=\max\{|C|: C\in\mathcal K,\ C\subseteq X\}.
\]

For every sufficiently large \(k\) there is a connected noncomplete double-critical \(k\)-chromatic graph \(G\) containing an induced copy of \(H\) such that, simultaneously for all \(X\subseteq V(H)\),

\[
d_G(X)=\min\{\chi(H[X]),\,r(X)+1\}. \tag{2}
\]

We may require that \(G\) have no universal vertex, have minimum degree at least \(k+1\), and contain a \(K_k\) minor.

\end{theorem}

For example, on a four-clique choose the singletons and just one edge \(uv\) as the nonempty members of \(\mathcal K\). All six edges save two colors. Of the four triangles, precisely the two through \(uv\) save three. The entire clique saves three. More generally, draw any graph on the vertices of a clique and choose its edges, the singletons and the empty set. The triples saving three are exactly those containing a drawn edge.

Figure~\ref{fig:marked} shows the four-clique example.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=1.05]
\node[vertex] (u) at (0,1.2) {$u$}; \node[vertex] (v) at (2,1.2) {$v$};
\node[vertex] (a) at (0,-.6) {$a$}; \node[vertex] (b) at (2,-.6) {$b$};
\draw[very thick,classorange] (u)--(v); \draw (u)--(a)--(b)--(v) (u)--(b) (v)--(a);
\node[align=left,anchor=west] at (2.65,.3) {$\{u,v,a\},\{u,v,b\}:\ d_G=3$\\
$\{u,a,b\},\{v,a,b\}:\ d_G=2$\\[2pt]
$\{u,v,a,b\}:\ d_G=3$};
\end{tikzpicture}
\caption{The marked four-clique in Theorem~\ref{stmt:1.2}. The thick orange edge is the chosen two-element face. All six edges are present and each saves two colors; the displayed larger losses depend on whether the set contains $uv$.}
\label{fig:marked}
\end{figure}

\subsection{One extra color}\label{one-extra-color}

The formula in (2) suggests the construction. Suppose an induced copy of \(H\) in a graph \(J\) already has losses \(r(X)\). Add a stable set \(A\) that costs one extra color. After deleting \(X\) it costs either zero or one. Thus, for \(G=J+A\),

\[
d_G(X)=d_J(X)+
\begin{cases}
1 & \text{if an optimal coloring of }J-X\text{ extends to }G-X,\\
0 & \text{otherwise}.
\end{cases} \tag{3}
\]

Thus one question governs every prescribed loss. Can we extend an optimum after deleting \(X\) whenever (1) permits the extra saving? For an old edge saving only one color we want exactly the same thing.

Here is how to do it for one such edge \(xy\). If \(\chi(J)=T\), partition \(J-\{x,y\}\) into \(T-1\) stable sets. For each set add a vertex adjacent to its complement in \(J\). Keep the added vertices independent. They can all reuse colors after the deletion. Before deletion, reusing colors would require \(T-1\) different whole classes inside the prescribed sets, leaving just one color for \(x\) and \(y\).

Two difficulties remain. Different deletions need different partitions, and every new edge must itself save two colors. Both are questions of choice. A new vertex can reuse a color as soon as \textbf{one whole color class} lies among its nonneighbors. In a join, that class can come from any factor. We use this freedom to choose which requests for classes have to be met. Sections 2 and 3 give a single extension theorem for this purpose. Section 4 constructs the requests from partitions with specified singleton classes. Section 5 proves that the partitions can be chosen, and Section 6 finishes the proofs. Sections 7 and 8 give converse criteria for splits and extensions.

\subsection{The Tihany problem}\label{the-tihany-problem}

For \(a,b\ge2\), an \emph{\((a,b)\)-split} partitions the vertices into two sets inducing graphs of chromatic numbers at least \(a\) and \(b\), respectively. The Erdős--Lovász Tihany conjecture (Erdős Problem~628~\cite{erdos628}), originating at the 1966 colloquium {[}6, 15{]}, asks for every such split when \(a+b=k+1\) and \(k=\chi(G)>\omega(G)\), where \(\omega\) is the clique number. Disjoint subgraphs suffice, since spare vertices may be assigned to either side.

A graph is \emph{vertex-critical} if deleting any vertex saves one color. Double-critical graphs are vertex-critical. For a vertex on an edge, delete both ends and restore the other end. The one-vertex case is immediate. Hence a noncomplete double-critical graph cannot contain \(K_k\), since deleting a vertex outside the clique would leave it intact. Any side requiring two colors contains an edge, so the other side needs at most \(k-2\) colors. This proves the Tihany consequence of Theorem 1.1. Corollary 7.2 gives every interior split for the same examples.

The \emph{join} \(G\vee H\) adds all edges between two disjoint graphs. Its factors use disjoint palettes, so chromatic numbers add and each factor keeps its losses. In particular, a join of vertex-critical graphs is vertex-critical and every edge between factors saves two colors.

\begin{lemma}[Cone lemma {[}8, Proposition 4.1{]}]\label{stmt:1.3}

For nonempty \(G\), the cone \(G\vee K_1\) is double-critical if and only if \(G\) is. It is complete if and only if \(G\) is.

\end{lemma}

\emph{Proof.} An edge from the new vertex to \(x\) saves \(1+d_G(\{x\})\) colors. Thus the cone is double-critical exactly when \(G\) is vertex-critical and all its edges are double-critical. A nonempty vertex-critical graph is connected, since some component attains its chromatic number. Completeness follows by restriction. \(\square\)

Dharmarajan and Ramachandran {[}3{]} assert in their abstract that the conjecture holds for graphs with a universal vertex and then in general. By Lemma 1.3 the first assertion alone implies the general one. The example at \(k_\star+1\) in Theorem 1.1 conflicts with that first assertion. Our comparison is with the published abstract. We have been unable to examine the full argument and do not identify a particular error in it.

\subsection{Related work}\label{related-work}

Mozhan {[}10{]} and Stiebitz {[}17{]} proved the five-color case independently. The smaller cases also follow by taking cones. Rolek and Song {[}14{]} proved the assertion for claw-free graphs through eight colors. Longbrake and Tariq {[}9{]} state the double-critical question as Conjecture 1.5 and study Tihany splits in claw-free graphs. Balogh, Kostochka, Prince and Stiebitz {[}1{]} proved the Tihany conjecture for quasi-line graphs and for graphs of independence number two. Song {[}16{]} proves it for even-hole-free graphs. The examples below have induced claws, induced four-cycles and arbitrarily large stable sets.

There is a related embedding theorem for ordinary edge-criticality. Greenwell and Lovász {[}7{]} and Müller {[}11, Theorems 2 and 3{]} studied which graphs occur as induced subgraphs of graphs in which deleting any edge lowers the chromatic number. For example, Müller\textquotesingle s Theorem 3 permits an induced embedding for \(k\ge4\) if for each edge of the given graph one can color the graph minus that edge in at most \(k-1\) colors with its ends alike. Double-criticality implies ordinary edge-criticality. After deleting both ends, restore them in one common fresh color with their edge omitted. The converse fails already on an odd cycle of length at least five.

Prescribing the restrictions of optimal colorings is a different question. Müller {[}11{]} and, for circular colorings, Nešetřil and Zhu {[}12{]} prescribe the possible restrictions of colorings to distinguished vertices, up to color symmetries. Voloshin {[}18{]} realizes families of partitions by mixed hypergraphs. Consider again the four-clique above. Every coloring restricts to the same partition into four singletons. Whether a triangle saves three depends on whether its three vertices can be singleton classes simultaneously in the ambient graph. Chromatic stability asks how few vertices can be deleted to reduce the chromatic number {[}2{]}. Formula (2) prescribes the reduction for each set in a fixed induced graph, while imposing double-criticality on every edge of the ambient graph.

A Lean formalization of Theorems~\ref{stmt:1.1} and~\ref{stmt:1.2}, using the revised construction, is available in~\cite{leanformalization}.

\section{An extension theorem}\label{an-extension-theorem}

Let \(J\) be vertex-critical and \(\chi(J)=T\). An \emph{extension} of \(J\) adds a nonempty stable set \(A\), each of whose vertices has a neighbor in \(J\), so that

\[
\chi(J+A)=T+1,\qquad \chi((J+A)-\{a,z\})=T-1
\quad(a\in A,\ z\in N_J(a)).
\]

This definition takes care of all new edges. By (3), to make the extension double-critical it remains to extend an optimum after each old edge deletion of loss one.

\subsection{Requests and choices}\label{requests-and-choices}

In a factor \(F\) of a join, a \emph{request} \(Q\subsetneq V(F)\) asks for a color class contained in \(Q\). A coloring \emph{serves} the request if it has such a class. It serves a family if it serves each member, possibly using the same class more than once. We use the same definition after deletions. A new vertex with neighborhood \(V(F)\setminus Q\) in \(F\) can use precisely the colors serving \(Q\). The empty request can never be served.

For a target \(X\subseteq V(F)\) consider a nonempty list \(\mathcal B\) of nonempty sets of requests. A \emph{transversal} is a set of requests meeting each list member. We require the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Before deletion.} Every optimum of \(F\) fails all the requests in some \(B\in\mathcal B\).
\item
  \textbf{After deleting the target.} Some optimum of \(F-X\) serves a transversal.
\item
  \textbf{After deleting a neighbor.} For every request \(Q\) on the list and every \(z\notin Q\), there is a transversal \(D\) containing \(Q\) such that some optimum of \(F-z\) serves \(D\setminus\{Q\}\).
\end{enumerate}

The first condition says that no optimum of \(F\) can serve a transversal. The freedom in the third is essential to the construction. The transversal can depend on both \(Q\) and \(z\).

To select a transversal we use other factors. A vertex-critical graph \emph{encodes a bit} if its vertices split into two nonempty parts \(V_0,V_1\) such that

\begin{itemize}
\tightlist
\item
  in every optimum some part meets every class,
\item
  for \(z\in V_i\) some optimum after deleting \(z\) has a class in \(V_i\).
\end{itemize}

Here and below a class \emph{in} a part is wholly contained in it. By restoring \(z\) in a fresh color we can also get a class in either prescribed part before deletion. For a new vertex adjacent precisely to \(V_i\) in this factor, a coloring in which \(V_i\) meets every class denies it all colors of the factor. A class in \(V_{1-i}\) gives it a color.

\begin{theorem}[Simultaneous extension]\label{stmt:2.1}

Let \(J\) be a join of vertex-critical factors, \(N\) of them designated to encode bits. Specify a finite list of targets, each lying in one factor and satisfying the three conditions above in that factor. If \(N\) is sufficiently large in terms of the lists, there is an extension \(G\) of \(J\) with

\[
d_G(X)=d_J(X)+1
\]

for every target. In particular \(G\) is double-critical if the targets include all edges of loss one.

More precisely, let \(L\) count the targets, and bound the number of list members and the number of distinct requests for \emph{each} target by \(b\) and \(s_0\), respectively, both positive. It suffices that

\[
j=\lceil\log_2(s_0(b+4))\rceil,\qquad
R=1+b(6j+2),\qquad N\ge 2R,\qquad L<2^{N-2R}. \tag{4}
\]

The factors encoding bits may themselves contain targets.

\end{theorem}

\subsection{Boxes}\label{boxes}

A \emph{box} in a binary cube fixes some coordinates and leaves the others free. A box is \emph{active} at a word if it contains the word. We keep different occurrences of a request distinct.

\begin{lemma}[Choosing a transversal]\label{stmt:2.2}

For a list \(\mathcal B\) as above there is a family of boxes labeled by its requests on at most \(b(6j+2)\) bits with these properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At every word the active labels form a transversal.
\item
  For any transversal \(D\) there is a word with all active labels in \(D\).
\item
  For any box labeled \(Q\in D\) we may in addition make it the only active box labeled \(Q\), while prescribing any one bit to any value allowed by that box.
\end{enumerate}

\end{lemma}

We prove the lemma in Section 3. Its last assertion distinguishes a vertex from every other vertex making the same request.

\emph{Proof of Theorem 2.1.} Write one coordinate for each designated factor. For each target reserve \(R\) free coordinates, including its own if designated, and fix all others to obtain a box, called its cell. Choose the fixed values so the cells are disjoint. For any prescribed directions there are \(2^{N-R}\) candidate cells, and an earlier cell excludes at most \(2^R\) of them, one per point. Thus (4) suffices. Make each leftover word a cell by itself.

In a target cell use Lemma 2.2 on its free coordinates other than the target factor. This fits by (4). Keep the fixed coordinates of the cell in every resulting box, leaving unused coordinates free. In a leftover cell take just its one point as an unlabeled box.

Figure~\ref{fig:direct-cells} illustrates these two levels of the construction.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.60cm,y=0.60cm,>=Stealth]
  \node[anchor=south] at (2,4.35) {One common cube};
  \fill[classblue!12] (0,2) rectangle (2,4);
  \fill[classorange!12] (2,0) rectangle (4,2);
  \draw[gray!65,step=1] (0,0) grid (4,4);
  \draw[thick] (0,0) rectangle (4,4);
  \draw[classblue,very thick] (0,2) rectangle (2,4);
  \draw[classorange,very thick] (2,0) rectangle (4,2);
  \node[fill=white,inner sep=1.5pt] at (1,3) {target cell};
  \node[fill=white,inner sep=1.5pt] at (3,1) {target cell};
  \foreach \x/\y in {.5/.5,1.5/.5,.5/1.5,1.5/1.5,2.5/2.5,3.5/2.5,2.5/3.5,3.5/3.5}
    \fill (\x,\y) circle (1.45pt);
  \node[anchor=north,align=center] at (2,-.20) {Other words are\\singleton cells};
  \draw[-{Stealth[length=2.5mm]},thick,classblue] (2,3.4) -- (5.20,3.4);
  \node[anchor=south] at (7.35,4.35) {Inside a target cell};
  \fill[classblue!6] (5.4,0.5) rectangle (9.4,4);
  \draw[classblue,thick] (5.4,0.5) rectangle (9.4,4);
  \fill[classgreen!15,opacity=.8] (5.55,2.70) rectangle (9.25,3.85);
  \draw[classgreen,very thick] (5.55,2.70) rectangle (9.25,3.85);
  \fill[classorange!18,opacity=.8] (6.85,0.65) rectangle (8.05,3.85);
  \draw[classorange,very thick,dashed] (6.85,0.65) rectangle (8.05,3.85);
  \node[anchor=west,fill=white,inner sep=1pt] at (5.65,3.25) {\(Q_1\)};
  \node[fill=white,inner sep=1pt] at (7.45,1.30) {\(Q_2\)};
  \node[align=center,anchor=north] at (7.4,.26) {Free selector bits\\(target bit omitted)};
\end{tikzpicture}
\caption{Schematic of the direct one-cube extension. The reserved target cells are disjoint. Within a target cell the selector uses its free coordinates other than the target coordinate, if designated. Two of the selector’s labeled request boxes are shown; such boxes may overlap. Each box contributes one new vertex, and each unused word contributes a singleton cell.}
\label{fig:direct-cells}
\end{figure}

Add one vertex per box, keeping the new vertices independent. For a vertex corresponding to a box, take the following neighbors.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Factor & Neighbors in that factor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Its target factor, for a box labeled \(Q\) & \(V(F)\setminus Q\) \\
A bit fixed to \(i\) by the box & \(V_i\) \\
Any other factor & All vertices \\
\end{longtable}

The first two rows never overlap. Call a vertex active when its box is active. The proof now runs in two directions, from a coloring to a word and from a word to a coloring.

\textbf{Why an extra color is necessary.} Every optimal coloring of \(J\) uses an optimal palette in each factor. Choose in each designated factor a part meeting every class there. This gives a word. At a leftover point the corresponding vertex sees every color. In a target cell every active vertex sees every color outside the target factor. The active requests there form a transversal, which the optimum of the target factor cannot serve. One fresh color therefore suffices and is necessary.

\textbf{How to reuse the old colors.} Choose a cell and a word in it. In each bit factor other than the chosen target factor, take an optimum with a class in the indicated part. Then every inactive vertex can use an old color. Indeed, different cells disagree in a coordinate fixed by both, since compatible prescriptions have a common word. Within the cell an inactive box disagrees at a bit used by Lemma 2.2. Neither disagreement uses the chosen target factor. At a disagreement the inactive vertex sees just \(V_{1-i}\) where the word has \(i\), so it can take the color of the class in \(V_i\).

Use disjoint palettes throughout and color every remaining factor optimally. For a target \(X\), choose a transversal served after deleting \(X\). Use its cell and a word from part 2 of the lemma. All active vertices are served in the target factor, so exactly \(\chi(J-X)\) colors suffice.

Finally delete a new vertex \(a\) and a neighbor \(z\). Use the cell of \(a\). By vertex-criticality \(J-z\) needs \(T-1\) colors. We will use precisely those colors. There is only one possible constraint on the word. If \(z\) is in a bit factor outside the chosen target factor, prescribe the bit of its part. Adjacency guarantees that the box of \(a\) permits this value. The bit property then gives the required class even after deleting \(z\).

Suppose \(a\) has a request \(Q\). When \(z\) belongs to the target factor, use the third request condition at \(z\). When \(z\) lies elsewhere, use it at any \(y\notin Q\) and restore \(y\) alone in a fresh color. In either case the target factor has an optimum serving \(D\setminus\{Q\}\) for some transversal \(D\) containing \(Q\). By part 3 of the lemma we can honor the bit prescription and leave \(a\) as the only active occurrence of \(Q\). All surviving active vertices are served.

If \(a\) belongs to a leftover cell, take its unique point as the word. There are no other active vertices. This proves the extension property.

If the list includes every old edge of loss one, these edges now save two colors. Every old edge already saving two, including every edge between factors, keeps that loss by (1) and (3). The join is connected and each new vertex has a neighbor in it. \(\square\)

\section{Choosing a transversal}\label{choosing-a-transversal}

Give each \(B\in\mathcal B\) its own group of bits and let it report one \(Q\in B\). The reported labels automatically meet every \(B\). The difficulty is repetition. If three groups must report the same request, deleting a vertex representing one report still leaves two others making that request.

\subsection{Suppressing repetitions}\label{suppressing-repetitions}

Give each report a second entry \(i\) in a cycle of length \(\ell\), where \(\ell\) is the least multiple of four greater than \(b\). Use the rule

\[
\text{Keep }(Q,i)\quad\Longleftrightarrow\quad
\text{no group reports }(Q,i+1). \tag{5}
\]

Every reported label survives somewhere. Otherwise its nonempty set of indices would be closed under successor and hence fill a cycle longer than the number of groups. Conversely, to make a particular \((Q,i)\) the sole survivor of its label, have every other group containing \(Q\) report \((Q,i-1)\).

To implement the rule by boxes, a competing group must therefore \textbf{exclude} \((Q,i+1)\) while allowing \((Q,i-1)\) at a point belonging to just one box. These two indices differ by two. Color the cycle \(0,0,1,1,0,0,1,1,\ldots\) so that they always have opposite colors.

\subsection{A parity construction}\label{a-parity-construction}

Call a point of a box \emph{private} if it lies in no other box of the given family, as in irredundant families of subcubes {[}5{]}.

\begin{lemma}\label{stmt:3.1}

Let a finite alphabet be partitioned into two nonempty color classes, \(0\) and \(1\), each of size at most \(2^j\). There is a map from \(6j+2\) bits onto the symbols such that

\begin{itemize}
\tightlist
\item
  any symbol can be obtained with any one bit prescribed,
\item
  for each symbol \(a\) the words avoiding \(a\) are covered exactly by boxes, each of which has a private point reporting any prescribed symbol of the opposite color, even with one bit prescribed to any value allowed by the box.
\end{itemize}

\end{lemma}

\emph{Proof.} First ignore the one-bit prescription. Use a word \(y=(y_0,\ldots,y_j)\) and two words \(z^0,z^1\) of length \(j\). All sums here are modulo two. The parity of \(y\) chooses which word to read. More precisely, compute

\[
c=y_0+\cdots+y_j,\qquad x=(y_1,\ldots,y_j)+z^c .
\]

For each color partition the \(j\)-bit words into prefix classes, one per symbol of that color. This is possible by starting with the empty prefix and splitting a shortest prefix into its two children until the desired number is reached. Report the symbol of color \(c\) whose prefix agrees with the beginning of \(x\). For any fixed \(y\) we can report any symbol of its color by choosing \(z^c\).

Let the forbidden symbol have color \(c\) and prefix length \(e\). Freeze \(z^c\) and the tail \(y_{e+1},\ldots,y_j\) in every possible way. In each resulting slice there is \textbf{exactly one forbidden choice} of \((y_0,\ldots,y_e)\). The prefix fixes \(y_1,\ldots,y_e\) and parity fixes \(y_0\).

Cover its complement by the \(e+1\) boxes each requiring a disagreement at one specified position. A disagreement at that position alone is private. This single flip reverses the parity, so the entirely free word \(z^{1-c}\) can now report any desired symbol of the other color. Different slices are disjoint.

Finally replace each bit by the sum of two bits. For each fixed bit of a box use both ways of fixing its pair to the required sum, making a separate box for each combination. Leave free pairs free. Every lift of a private point lies in just one lifted box. Within a specified lift, a prescribed bit in a fixed pair is already correct if allowed, and in a free pair its mate supplies the required sum. The same argument without a box gives the first assertion. This uses \(2(3j+1)\) bits. \(\square\)

\subsection{Proof of Lemma 2.2}\label{proof-of-lemma-2.2}

In the group for \(B\) apply Lemma 3.1 to the symbols \((Q,i)\) with \(Q\in B\), colored as above. There are at most \(s_0\ell\le s_0(b+4)\le 2^j\) symbols. For each possible report \((Q,i)\) in this group form all product boxes with the following factors.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Group
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Factor
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
The reporting group & One point reporting \((Q,i)\) \\
Any other group containing \(Q\) & One box of the cover excluding \((Q,i+1)\) \\
All others & The full cube \\
\end{longtable}

Label the product \(Q\). A report has an active product exactly when it is kept by (5). Thus the active labels are precisely the reported labels. This proves the first assertion. For the second let each \(B\) report a label in \(B\cap D\).

For the last assertion fix the particular product to be isolated. Use its reporting point. In every competing group choose a private point of its indicated box reporting \((Q,i-1)\). In every remaining group choose a label from \(B\cap D\). These last groups cannot report \(Q\). The competing reports are suppressed, and privacy leaves just the specified product for the surviving report. A prescribed bit is either fixed at the reporting point or accommodated in its own group by Lemma 3.1. \(\square\)

\section{Prescribing losses by singleton classes}\label{prescribing-losses-by-singleton-classes}

To realize \(r(X)\), make each chosen clique appear as the set of marked singleton classes in some optimum. To prove the matching upper bound, we need control over all colorings with few colors. We describe the partitions first and isolate the part of the argument that forces this control.

Fix \(H,\mathcal K\) as in Theorem 1.2. For Theorem 1.1 we also allow no marks. Put \(h=\max(3,|V(H)|)\), taking \(h=3\) without marks. For an integer \(d\) sufficiently large in terms of these data let

\[
p=3^{d-1},\qquad s=9p,\qquad t=p+s,\qquad f=6d+3,\qquad q=5d. \tag{6}
\]

Use \(m\) blocks of \(3p\) vertices each, with all marked vertices in one block. Section 5.2 specifies \(m\), which grows at most polynomially in \(d\). Write \(n=3pm\). Each block is the root of \(f\) partitions, called \emph{phases}, giving \(P=fm\) phases. A phase \(\pi\) has

\begin{itemize}
\tightlist
\item
  a \emph{special set} \(S_\pi\) of \(p\) vertices in its root, each forming a singleton class,
\item
  \(s\) further classes called \emph{bins}, each meeting any block at most once.
\end{itemize}

In the graph \(F\) two vertices are adjacent precisely when they never share a bin. On pairs of marks use the adjacency of \(H\) instead. Every bin stays stable since all marks lie in one block. We choose the marks in each \(S_\pi\) to be a clique, so \(S_\pi\) too is a clique. Each phase now displays a \(t\)-coloring. Write

\[
r_F(X)=\max_\pi |X\cap S_\pi|.
\]

Deleting \(X\) in a maximizing phase saves at least \(r_F(X)\) of the displayed colors.

\subsection{Choosing the singletons}\label{choosing-the-singletons}

We choose the special sets so that

\begin{itemize}
\tightlist
\item
  their traces on the marks are faces of \(\mathcal K\) and include every maximal face,
\item
  for each ordered pair \(z\ne w\) at least two special sets contain \(z\) and omit \(w\),
\item
  \(|S_\pi\cap S_\rho|<p-h\) for \(\pi\ne\rho\).
\end{itemize}

In particular \(r_F(X)=r(X)\) on the marks. The separation will allow the deletion of any neighbor. The intersection bound will let the singletons of one phase distinguish it from all others, even after \(h\) deletions.

Identify each block with the ternary words of length \(d\). Take all three level sets of each of the following forms modulo three, with cyclic subscripts,

\[
x_i,\qquad x_i+x_{i+1}\quad(1\le i\le d),\qquad \sum_i x_i .
\]

Each level has size \(p\), and distinct levels meet in at most \(p/3\) vertices by pairwise linear independence of the forms. Two words differ on at least four forms. One differing coordinate changes both incident sums and the total. Two or three differing coordinates have at least two boundary edges on the cycle, whose sums change. Four or more suffice by themselves.

Only the marked block needs adjustment. Reserve two distinct forms per mark, with no reuse, and prescribe that mark alone in all six of their levels. Reserve one further level per maximal face and prescribe that face. Prescribe empty trace elsewhere. Restore each level to size \(p\) by changing at most \(h\) unmarked memberships, using distinct adjustment vertices over all levels. For large \(d\) there are enough forms, and \(fh+h<p\) leaves enough choices inside and outside each level.

Two unmarked vertices lose at most two of their four separations. Of the six levels for a mark, at least four originally omit any given unmarked vertex and at most one adjustment concerns it. Conversely an unmarked vertex still belongs to at least \(2d\) levels and a mark belongs to at most \(6+|\mathcal K|\). Distinct marks separate by their reservations. Every vertex occurs at least twice, which handles different blocks. Intersections grow by at most \(3h\), counting the marks and both adjustments. This proves the three requirements.

\subsection{What the bins must guarantee}\label{what-the-bins-must-guarantee}

\begin{lemma}[Partitions]\label{stmt:4.1}

For the special sets above one can choose the bins and divide the blocks into two types, each containing at least \(2s\) vertices, so that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  every bin contains at least \(q\) vertices, and bins of different phases meet in at most \(32\) vertices,
\item
  \(\chi(F)=t\) and \(d_F(X)=r_F(X)\) for all \(|X|\le h\),
\item
  in every optimum there is a phase \(\pi\) such that each bin of \(\pi\) contains a class of at least \(q\) vertices meeting the type of the root. Each of the remaining \(p\) classes contains a different vertex of \(S_\pi\).
\end{enumerate}

Without marks \(d=96\) suffices. Section 5 proves the lemma.

\end{lemma}

It follows that \(F\) is vertex-critical since every vertex is special somewhere. It encodes a bit. Indeed, the type of the root of the phase in part 3 meets every class. To delete \(z\), use a phase in which it is special. The \(p-1\) other singletons are of its type.

\subsection{Which classes to request}\label{which-classes-to-request}

For an edge \(xy\) of loss one choose a phase in which \(x\) is special. The vertex \(y\) lies in a bin \(C\). Requesting \(C\setminus\{y\}\) forces \(y\) to leave its bin. To keep it out of the surviving special classes, we need only require singletons at the special vertices that could share its color. The same argument works for any small set.

\begin{lemma}\label{stmt:4.2}

If \(|X|\le h\) and \(\chi(F[X])>r_F(X)\), the three conditions of Section 2 hold with at most \(n+h\) requests and \(P+h(P+h+1)\) list members.

\end{lemma}

\emph{Proof.} Choose \(\rho\) maximizing \(|S_\rho\cap X|\) and put \(Y=X\setminus S_\rho\). Use all singleton requests and the remainders

\[
\mathcal R=\{C\setminus X:C\text{ is a bin of }\rho,\ C\cap Y\ne\varnothing\}.
\]

Each remainder has size at least \(q-h>32\). Every request meets each block at most once.

Let \(A\) consist of the remainders and the singleton of each vertex of \(S_\rho\setminus X\) nonadjacent to some \(y\in Y\). Say an optimum \emph{follows} a phase if it has the form in part 3 of Lemma 4.1. No optimum following \(\rho\) can serve \(A\). Only the class assigned to \(C\) can serve \(C\setminus X\), since every other bin is disjoint from \(C\) and each special class contains a vertex outside \(C\). Thus all of \(Y\) must leave their bins. No vertex of \(Y\) can enter another bin class, and the only surviving special vertices with which it might share a class have been required to stand alone. All of \(X\) would have to fit in the \(r_F(X)\) classes belonging to \(S_\rho\cap X\), a contradiction.

Write \(U_\pi\) for the singleton requests outside \(S_\pi\). The list is

\[
\begin{aligned}
B_\pi&=\{Q: Q\text{ is a request and }Q\cap S_\pi=\varnothing\}
   &&(\pi\ne\rho),\\
B_{\rho,Q}&=U_\rho\cup\{Q\} &&(Q\in A).
\end{aligned} \tag{7}
\]

The disjointness in the first line is essential. To see why, consider just the request rule on the cycle \(0,1,\ldots,6,0\). In the optimum \(\{0\},\{1,3,5\},\{2,4,6\}\), deleting \(0,1\) leaves the request \(\{3,5\}\). The different optimum \(\{3\},\{4,6,1\},\{5,0,2\}\) already serves it by the singleton \(\{3\}\). Thus a remainder can be served even when no large class fits inside it.

\textbf{Before deletion.} Take a phase \(\pi\) that the optimum follows. Every request of \(U_\pi\) fails, since each bin class has at least \(q\) vertices. For \(\pi=\rho\) some member of \(A\) fails as well. For \(\pi\ne\rho\) no special class can serve a listed remainder by disjointness, and no bin class can serve it since \(q>32\).

\textbf{After deleting \(X\).} The displayed coloring of \(\rho\) restricted to \(F-X\) is optimal. It serves \(A\) and all singletons of \(S_\rho\setminus X\). These singletons meet every \(B_\pi\) with \(\pi\ne\rho\) because \(|S_\rho\setminus X|\ge p-h>|S_\rho\cap S_\pi|\).

\textbf{After deleting a neighbor.} Given \(Q\) and \(z\notin Q\), choose \(\pi\ne\rho\) with \(z\in S_\pi\) and \(S_\pi\cap Q=\varnothing\). There is at most one point of \(Q\) in the block of \(z\), and at least two choices of phase before excluding \(\rho\). Now \(Q\in B_\pi\). The singletons of \(S_\pi\setminus\{z\}\) meet every list member belonging to a different phase by the same intersection bound. Together with \(Q\) they form the desired transversal, since deleting \(z\) in the displayed coloring serves all these singletons.

There are at most \(h\) remainders. Each \(y\in Y\) has at most \(P+h\) nonneighbors in \(S_\rho\), one possible bin companion per phase and at most \(h\) marked exceptions. Thus \(|A|\le h+h(P+h)\), proving both bounds. \(\square\)

\section{Why an optimal coloring follows one phase}\label{why-an-optimal-coloring-follows-one-phase}

We prove Lemma 4.1. In a given phase the special clique costs \(p\) colors. For each bin we will exhibit \(q\) vertices adjacent to the entire special clique. Call them the bin\textquotesingle s \emph{witnesses}. They cannot move to a special class. The only possible economy would be to mix bins of different phases. We first count exactly what such an economy would require.

\subsection{Counting the missing bins}\label{counting-the-missing-bins}

Call a stable set \emph{large} if it contains at least \(200\) unmarked vertices. We seek three properties of the partitions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Recognition.} Bins of different phases meet in at most \(32\) vertices. Every large stable set lies in a unique bin among all phases.
\item
  \textbf{Coverage.} Any collection of at most \(10p\) bins covering all but at most \(2000p\) vertices includes more than \(s-p/4\) bins of one phase.
\item
  \textbf{Missing bins.} For \(1\le u\le p/4\), take any \(u\) bins of one phase and at most \(u\) bins of other phases. The latter cover fewer than \((q-200-h)u\) of the \(qu\) witnesses of the former.
\end{enumerate}

Let \(|X|\le h\). Color \(F-X\) in at most \(t-r_F(X)\) colors, as we can by restricting a maximizing phase. Assign each large class to its bin. Each small class contains at most \(199\) unmarked vertices. Allowing also for marks and deleted vertices, at most \(199\cdot10p+2h\le2000p\) vertices lie outside the assigned bins. By coverage, \(s-u\) distinct assigned bins belong to one phase \(\pi\), with \(0\le u<p/4\).

The color budget is

\[
\underbrace{s-u}_{\text{represented bins}}+
\underbrace{p-r_F(X)}_{\text{surviving special clique}}+
\underbrace{u}_{\text{at most this many left}}
=t-r_F(X).
\]

The first two lower bounds count disjoint classes because the bins of \(\pi\) miss \(S_\pi\). If \(u>0\), each missing bin has at least \(q-1-h\) surviving unmarked witnesses. None can enter a represented bin of \(\pi\) or a special class. The remaining small classes take at most \(199u\) of them. At least \((q-200-h)u\) witnesses must therefore lie in at most \(u\) bins of other phases, a contradiction.

Thus \(u=0\) and the coloring uses exactly \(t-r_F(X)\) colors. Taking \(X=\varnothing\) first proves \(\chi(F)=t\), hence the loss formula. In an optimum each represented bin has exactly one class and all its witnesses must belong to that class. It remains to arrange the three properties with witnesses of the same type as the root. The numbers \(32\) and \(200\) have no special role beyond separating intersections, large classes and the \(q\) witnesses.

\subsection{Reserving the witnesses}\label{reserving-the-witnesses}

We need an auxiliary graph on the blocks. Its purpose is to reserve pairs of blocks for one phase each. At every other phase those two blocks will use disjoint sets of bin names.

Let \(D\) be the least power of two at least \(6fq\). Take the bipartite incidence graph of the \(D^2\) points and the \(D^2\) lines \(y=ax+b\) over the field of order \(D\). It is \(D\)-regular and has no four-cycle, since two points lie on at most one such line. Orient each edge so that every outdegree is \(D/2\). Indeed, in a finite graph of even degrees, one may remove cycles successively until no edges remain, orienting each cycle consistently.

For completeness the field exists by splitting \(Z^D-Z\) over the two-element field. Adjoin roots successively by taking the polynomial ring modulo an irreducible factor, a field by the Euclidean algorithm. Each step adds a linear factor until the polynomial splits. Its derivative is \(-1\), so the \(D\) roots are distinct. Repeated squaring shows that the roots are closed under addition and multiplication, and nonzero roots under inversion. They form the required field.

Use \(M=4096d\) disjoint copies of this graph, one block per vertex. Thus \(m=2D^2M\), and \(m,P\) are polynomially bounded in \(d\) since \(D<12fq\). Give the first half of the copies type \(0\) and the rest type \(1\). Both types have at least \(2s\) vertices of \(F\). Each root assigns \(3q\) of its outgoing edges to each of its \(f\) phases without reuse, possible since \(D/2\ge3fq\).

In a fixed phase \(\pi\) divide the \(s\) bin names into nine groups of \(p\). Each block uses three groups, one ordinary vertex per name, except that the root uses two groups for its \(2p\) ordinary vertices. In the auxiliary graph give the root groups \(1,2\). Divide its \(3q\) assigned neighbors into three sets of size \(q\) and give them respectively

\[
\{1,2,3\},\qquad \{4,5,6\},\qquad \{7,8,9\}.
\]

Every name now occurs in exactly \(q\) assigned blocks. Its occupants there are its witnesses. Give all other neighbors of the root groups \(3,4,5\).

It remains to make the palettes disjoint on every edge except those assigned to \(\pi\). Choose two disjoint default triples, one per side of the bipartition. Use them at distance at least three from the root and in the other components. Each block at distance two has only one neighbor at distance one, by the absence of four-cycles. Avoid that neighbor\textquotesingle s triple and the opposite default triple. At least three groups remain. This covers every edge because distances of adjacent vertices from the root differ by one in its component.

Each witness has the type of the root because their blocks belong to the same copy of the auxiliary graph. It is adjacent in \(F\) to every member of \(S_\pi\). In phase \(\pi\) special vertices use no bin name. In every other phase the witness block and the root have disjoint palettes, since their edge was assigned only once. A cross-block pair cannot consist of two marks.

\subsection{The random choices}\label{the-random-choices}

Independently for each phase and each auxiliary graph copy, permute the \(s\) names uniformly, using the same permutation throughout that copy and carrying the witness assignments along. Then, given these palettes, independently for each block and phase, send the ordinary vertices uniformly and bijectively to their palette. Equal names in a phase form its bins.

The common permutations preserve all required disjointness relations. Independence between copies gives coverage, while the bijections within blocks give recognition and control of missing bins. We bound the failure probabilities separately. Throughout, \(h\) is fixed.

\subsection{Recognition}\label{recognition}

Condition on the palettes. In any phase a specified vertex has probability at most \(1/(2p)\) of receiving a specified name, and probability zero if special.

Fix a bin \(C\) of phase \(\pi\) and a vertex \(v\), possibly in \(C\). Reveal \(C\) and the names of \(v\) in all other phases. For each other block contributing a vertex to \(C\), the chance that this vertex shares a name with \(v\) in some other phase is at most \(P/(2p)\). Different blocks have independent unexposed bijections. Summing over \(C,v\) and choices of \(32\) blocks bounds the probability of \(32\) such matches by

\[
nsP\left(\frac{mP}{2p}\right)^{32}. \tag{8}
\]

Outside this event two bins of different phases cannot share \(33\) vertices, by choosing \(v\) in the intersection. Also, if a stable set has \(32\) unmarked members in \(C\), it lies in \(C\). Indeed, a vertex outside \(C\) would have to match all \(32\) in other phases. It cannot be in one of their blocks, where it would be adjacent to the unmarked member.

It remains to exclude \(200\) unmarked vertices forming a stable set with at most \(31\) in any bin. They occupy distinct blocks. For a fixed ordered choice reveal their names successively. Vertex \(i\) must meet its predecessors in at least \(\lceil(i-1)/31\rceil\) phases. In a specified phase it matches a previous name with probability at most \(200/(2p)\), regardless of earlier exposures. These bounds multiply for specified phases since the new block has fresh independent bijections. Allow \(P\) choices for each required phase. The sum of the required counts is at least \(200\cdot199/62>640\), giving the failure bound

\[
n^{200}\left(\frac{200P}{2p}\right)^{640}. \tag{9}
\]

Both bounds tend to zero since \(n=3pm\) and \(m,P\) grow at most polynomially in \(d\). Uniqueness follows from the intersection bound.

\subsection{Coverage}\label{coverage}

Choose one representative block per copy of the auxiliary graph. In each phase its ordinary vertices receive a uniform injection into the \(s\) names by the common random permutation. Extend it uniformly to all \(3p\) vertices when the block is a root. This can only increase coverage. These injections are independent across representatives and phases.

Fix at most \(10p\) bins with \(a_\pi\le s-p/4\) names from each phase. In a representative, think of its vertices as the first \(3p\) of \(s\) positions. Each phase covers a uniform \(a_\pi\)-subset of the positions, independently of the other phases. A position escapes all phases with probability

\[
\theta=\prod_\pi(1-a_\pi/s)\ge 1/100 .
\]

Indeed the fractions sum to at most \(10/9\) and each is at most \(35/36\). At fixed sum, moving mass from the smaller of two positive fractions to the larger until one is zero or the other reaches the cap only decreases the product. At the maximum total the resulting product is \((1/36)(31/36)>1/100\).

The following elementary estimate handles the dependence between positions. If \(u\) positions are still uncovered and a uniform \(a\)-subset of the \(s\) positions is covered, let \(u'\) be the number left uncovered. For \(0<z\le1\),

\[
\mathbb E[z^{u'}\mid u]\le \big(z+(1-z)a/s\big)^u. \tag{10}
\]

For each of the \(u\) positions let \(I_i\) indicate coverage by the new subset. Expand \(z^{u'}=\prod_i(z+(1-z)I_i)\). Any \(l\) specified positions are all covered with probability at most \((a/s)^l\), by sampling without replacement. This proves (10).

Iterate (10) backwards over the phases. Each step multiplies \(1-z\) by \(1-a_\pi/s\). Taking \(z=1/2\) and using independence across representatives gives, for the total number \(Y\) of uncovered vertices there,

\[
\mathbb E[2^{-Y}]\le (1-\theta/2)^{3pM}\le \exp(-3pM/200).
\]

If coverage fails, \(Y\le2000p\) for some choice of names. Pad each list of names to length \(10p\) with blanks. Since \(2^{-Y}\ge2^{-2000p}\) on this event, the probability of failure is at most

\[
(1+sP)^{10p}\,2^{2000p}\exp(-3pM/200). \tag{11}
\]

Its natural logarithm divided by \(pd\) tends to \(10\log 3-3\cdot4096/200<0\).

\subsection{Missing bins}\label{missing-bins}

Fix a phase \(\pi\), a set of \(u\) missing names there, and at most \(u\) bins in other phases, where \(1\le u\le p/4\). Reveal all palettes and every bijection except those of the designated witness blocks in phase \(\pi\). The union of the chosen foreign bins is now fixed and meets each block in at most \(u\) vertices. The \(qu\) witness positions are fixed as pairs of blocks and names. Their occupants remain random.

As in (10), the chance that any \(l\) specified positions in the same block have occupants in the foreign union is at most

\[
\frac{\binom{u}{l}}{\binom{3p}{l}}\le \left(\frac{u}{3p}\right)^l .
\]

The block is different from the root and sampling is without replacement. The bounds multiply over different blocks. Allow all \(2^{qu}\) subsets of positions, including those that may receive marks or deleted vertices. This avoids any dependence on the eventual deletion or coloring.

There are at most \(s^u\) choices of missing names and \((1+sP)^u\) choices of foreign bins by padding. Since \(u/(3p)\le1/12\), the failure probability is at most

\[
P\sum_{1\le u\le p/4}
\left[s(1+sP)\,2^q\,12^{-(q-200-h)}\right]^u . \tag{12}
\]

The natural logarithm of the bracket divided by \(d\) tends to \(2\log 3-5\log 6<0\). Multiplying the geometric sum by the polynomially bounded \(P\) still gives a quantity tending to zero.

The four bounds (8), (9), (11) and (12) sum to less than one for large \(d\). Appendix A checks them without marks at \(d=96\). A choice satisfying all three properties therefore exists, proving Lemma 4.1. \(\square\)

\section{Proof of the main theorems}\label{proof-of-the-main-theorems}

Take \(F\) from Lemma 4.1. Let \(J\) be the join of \(N\) copies of \(F\), each encoding a bit. In each copy list every edge of loss one. In the first copy also list every set of marks \(X\) with \(\chi(H[X])>r(X)\). All these targets qualify for Lemma 4.2. For the edges this uses \(d_F(X)=r_F(X)\), and for the marks it uses \(r_F(X)=r(X)\).

The distinction between local and global choices in (4) is useful here. The bounds \(s_0=n+h\) and \(b=P+h(P+h+1)\), hence \(R\), are independent of \(N\). The number of targets is at most \(Nn^2+2^h\). Thus every sufficiently large \(N\) works. Theorem 2.1 gives a connected double-critical graph \(G_N\) with

\[
\chi(G_N)=Nt+1. \tag{13}
\]

The marks still induce \(H\). Their losses in the join are \(r(X)\), so by (1) and (3)

\[
r(X)\le d_{G_N}(X)\le \min\{\chi(H[X]),r(X)+1\}.
\]

If \(\chi(H[X])=r(X)\) the bounds agree. Otherwise \(X\) was a target. This proves (2) simultaneously for all \(X\).

Every old vertex belongs to a bin in a phase rooted in a different block. The bin has at least \(q\) vertices and at most one mark, so the vertex has a nonneighbor. There are at least two cells, since \(R<N\), and each contributes at least one vertex to the new stable set. Thus \(G_N\) has no universal vertex.

Without marks we may take \(d=96\) and \(N=2^{100}\) by Appendix A. This gives \(k_\star\) in (13). Taking successive cones proves Theorem 1.1, including the assertion about exactly one universal vertex.

\subsection{Minors and degrees}\label{minors-and-degrees}

Kawarabayashi, Pedersen and Toft {[}8{]} conjectured that every double-critical \(k\)-chromatic graph has a \(K_k\) minor. Rolek and Song {[}13{]} proved this for \(k\le9\). In \(G_N\) the minor is already present in \(J\).

Pair off the \(N\) copies of \(F\) and in each pair match their vertices bijectively across the join. Any two of the resulting disjoint edges are joined by an edge, even within one pair of copies. Contracting gives a clique of order \(n\lfloor N/2\rfloor\ge Nt+1\), since \(n\ge4t\) and \(N\ge3\).

Old vertices have degree at least \((N-1)n\). Each added vertex sees at least one whole type in every factor except possibly its target factor, so its degree is at least \(2s(N-1)\). Both bounds exceed \(10pN+2\). The general lower bound \(k+1\) for noncomplete double-critical graphs is due to Kawarabayashi, Pedersen and Toft {[}8, Proposition 3.9{]}.

Two nonadjacent vertices in each of two factors induce a four-cycle. Three unmarked vertices of one bin and any vertex of another factor induce a claw. The bin sizes grow without bound with \(d\).

\subsection{All sufficiently large chromatic numbers}\label{all-sufficiently-large-chromatic-numbers}

Cones preserve all old losses, but introduce universal vertices. To avoid them use the same \(F\) for \(N\) and \(N+1\). The two chromatic numbers

\[
a=Nt+1,\qquad b=(N+1)t+1
\]

are coprime, since a common divisor divides \(t\) and thus divides \(1\). Every \(k\ge(a-1)b\) has the form \(ia+jb\) for nonnegative integers \(i,j\). Choose \(0\le j<a\) by the residue modulo \(a\), so \(jb\le k\). Join \(i\) copies of \(G_N\) and \(j\) copies of \(G_{N+1}\). Every vertex keeps a nonneighbor, all old losses persist, and cross edges save two. Keep the marks in any one copy. Clique minors add under joins by keeping their branch sets, and degrees increase by at least the chromatic number of the other factors. This proves Theorem 1.2. Without marks \(a,b<2^{256}\), so \(k\ge2^{512}\) suffices without universal vertices. \(\square\)

\section{Which Tihany splits occur?}\label{which-tihany-splits-occur}

In the example of Section 1, either triangle avoiding the chosen edge needs three colors but saves only two. Its complement therefore needs at least \(k-2\) colors. A set completely joined to the triangle lets us shift the split one color at a time.

\begin{lemma}\label{stmt:7.1}

Let \(\chi(G)=k\), \(\chi(G[C])=c\) and \(d_G(C)<c\). If \(B\) is disjoint from and completely joined to \(C\), then \(G\) has an \((a,k+1-a)\)-split for every admissible integer \(c\le a\le c+\chi(G[B])\).

\end{lemma}

\emph{Proof.} Choose \(Y\subseteq B\) of chromatic number \(a-c\) by deleting vertices one at a time. The set \(C\cup Y\) needs \(a\) colors. Its complement needs at least \(k-(c-1)-(a-c)=k+1-a\). \(\square\)

\begin{corollary}\label{stmt:7.2}

In the unmarked construction at \(k_\star\) and all its iterated cones, the attainable pairs with \(a,b\ge2\) and \(a+b=k+1\) are exactly those with \(a,b\ge3\).

\end{corollary}

\emph{Proof.} In one copy of \(F\) choose a triangle \(C\) on three different blocks. Each chosen vertex rules out at most \(P\) vertices of a new block, one per phase, and \(2P<3p\). A special set meets \(C\) at most once, so the old join loses just one color on \(C\). Adding the final stable set increases the loss by at most one. The triangle contains a double-critical edge, hence loses exactly two, also after taking cones.

With \(j\) cone vertices take \(B\) to consist of them and the other \(N-1\) copies of \(F\). Its chromatic number is \((N-1)t+j\), where \(k=Nt+1+j\). Lemma 7.1 covers \(3\le a\le(k+1)/2\). Interchanging the sides covers the other half. Section 1 excludes the endpoints. \(\square\)

In fact any stable set costing one extra color on this old join would give all the interior splits by the same triangle. Conversely, if a graph has no \((3,k-2)\)-split, then every triangle saves three colors, since its complement can use at most \(k-3\). In every induced subgraph of chromatic number \(k-1\) each of its triangles would then have to save at least two, by restricting the coloring after deletion.

\subsection{An exact criterion from optimal colorings}\label{an-exact-criterion-from-optimal-colorings}

For a \(k\)-chromatic graph \(G\) and \(X\subseteq V(G)\) put

\[
u(X)=\min_{\mathcal P}|\{C\in\mathcal P:C\cap X\ne\varnothing\}|,\qquad
 l(X)=\max_{\mathcal P}|\{C\in\mathcal P:C\subseteq X\}|,
\]

where \(\mathcal P\) ranges over optimal colorings. Writing \(\overline X=V(G)\setminus X\), we have

\[
l(X)=k-u(\overline X),\qquad l(X)\le\chi(G[X])\le u(X).
\]

Indeed a union of \(j\) whole classes needs \(j\) colors or the optimum could be improved.

\begin{theorem}\label{stmt:7.3}

For \(a,b\ge2\) with \(a+b=k+1\), the following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(G\) admits an \((a,b)\)-split.
\item
  Some \(X\) satisfies \(l(X)<a\le u(X)\).
\item
  Some \(X\) meets every union of \(b\) classes of an optimal coloring and contains no union of \(a\) classes of an optimal coloring.
\end{enumerate}

\end{theorem}

\emph{Proof.} The middle condition says \(u(X)\ge a\) and \(u(\overline X)\ge b\). A split gives these inequalities. Also \(u(X)\ge a\) means that no optimum has \(b=k-a+1\) classes disjoint from \(X\), giving the third formulation.

Suppose the two inequalities hold but the indicated sides do not give a split. By symmetry take \(\chi(G[X])<a\). Enlarge \(X\) one vertex at a time to the first set \(Z\) of chromatic number \(a\). If \(\chi(G-Z)\ge b\) we are done. Otherwise color \(Z\) minus its last vertex in \(a-1\) colors, give that vertex a new color and use at most \(b-1\) other colors outside \(Z\). This uses at most \(k\) colors and is therefore optimal. The last vertex was outside \(X\), so at most \(a-1\) colors touch \(X\), a contradiction. \(\square\)

Thus the attainable first parameters are the integers in the union of the intervals \((l(X),u(X)]\), restricted to \(2\le a\le k-1\). In the terminology of blockers {[}4{]}, failure means that the minimal unions of \(a\) classes are precisely the minimal transversals of the unions of \(b\) classes. Every such \(a\)-union hits every such \(b\)-union, even across colorings. Otherwise their complementary classes would cover \(G\) in \((b-1)+(a-1)=k-1\) stable sets. The theorem gives the reverse inclusion after taking minimal members.

For \(a=2\) an edge meets at least two classes in every optimum. Its endpoints can be singleton classes together precisely when its loss is two. Failure of a \((2,k-1)\)-split therefore forces every edge to be double-critical by applying the test to the two ends. Conversely, if all edges are double-critical then any side containing an edge leaves at most \(k-2\) colors necessary on the other side. Also, on a vertex-critical graph every nonempty stable set can be a whole class in some optimum. Its deletion saves exactly one by monotonicity and (1).

\section{Which graphs can be extended?}\label{which-graphs-can-be-extended}

In Section 2 the transversal could depend on the deleted neighbor. This distinction gives two exact criteria. With auxiliary factors we can make all such choices independently. Without them one family must work for every deletion.

\subsection{Allowing a join}\label{allowing-a-join}

Fix a vertex-critical \(t\)-chromatic graph \(F\), \(t\ge2\). A family of proper requests is \emph{impossible} if no optimum of \(F\) serves it. Start with \(\Lambda\) consisting of all proper subsets of \(V(F)\) as requests. In one round discard each \(Q\) for which the following test fails at some \(z\notin Q\).

\begin{quote}
There is an impossible \(D\subseteq\Lambda\) containing \(Q\) such that an optimum of \(F-z\) serves \(D\setminus\{Q\}\).
\end{quote}

For any proposed coloring of \(F-z\), it suffices to try all requests it serves in \(\Lambda\) together with \(Q\), since impossibility persists under enlargement. Iterate to a fixed family \(\Lambda_*\). This is the largest family passing all its tests. Indeed a family already passing them survives every round by induction. The empty request survives by itself.

Put \(\epsilon_F(X)=1\) if an optimum of \(F-X\) serves an impossible subfamily of \(\Lambda_*\), and put \(\epsilon_F(X)=0\) otherwise.

\begin{theorem}\label{stmt:8.1}

For \(X\subseteq V(F)\), let \(W\) range over the extensions of \(F\vee U\), where \(U\) varies over the vertex-critical graphs and the empty graph. Then

\[
\max_W d_W(X)=d_F(X)+\epsilon_F(X). \tag{14}
\]

A single \(W\) attains all maxima simultaneously. An extension attaining all maxima can be chosen connected, noncomplete and double-critical if and only if \(\epsilon_F(\{x,y\})=1\) for every edge \(xy\) of loss one in \(F\).

\end{theorem}

\emph{Proof.} Write \(A\) for the added set. For each \(a\in A\), let \(Q_a\) be its set of nonneighbors in \(F\). Retain the distinct proper requests as \(\Gamma\). For a fixed optimum of \(U\) consider all vertices of \(A\) with no color available in \(U\). Their proper requests form an impossible family \(D\). Otherwise a serving optimum of \(F\) would complete the coloring, since a request equal to \(V(F)\) can always be served in \(F\).

For \(z\notin Q_a\) color \(W-\{a,z\}\) in \(\chi(F\vee U)-1\) colors. The restriction to \(F-z\) and \(U\) uses all these colors in disjoint optimal palettes. Apply the preceding observation to this coloring of \(U\), including \(a\) in the test even though it was deleted. The coloring of \(F-z\) serves all of \(D\) except possibly \(Q_a\). If \(Q_a\) were absent, restoring \(z\) in a fresh color would serve \(D\) in an optimum of \(F\). Thus \(Q_a\in D\). This proves every test for \(\Gamma\), so \(\Gamma\subseteq\Lambda_*\).

Adding \(A\) can raise the loss on \(X\) by zero or one. A gain of one gives a coloring of \(W-X\) with just \(\chi(F-X)+\chi(U)\) colors. Apply the same observation to its restriction to \(U\). All proper requests in the resulting impossible family must be served in the optimum on \(F-X\). This proves the upper bound in (14).

For the reverse direction take the requests \(\Lambda_*\) and list, for every optimum of \(F\), the full set of requests it fails to serve. Each such set contains the empty request. A transversal of this list is exactly an impossible family. Thus every \(X\) with \(\epsilon_F(X)=1\) satisfies the three conditions of Section 2 with this list.

Join \(F\) to \(N\) copies of an unmarked graph from Lemma 4.1, using the latter for bits. List all qualifying subsets of \(F\) and all edges of loss one in the bit factors. The latter qualify by Lemma 4.2. The local lists are fixed and the number of targets grows at most linearly in \(N\). Theorem 2.1 therefore applies for large \(N\). It attains all the maxima, including those with \(\epsilon_F(X)=0\) by the upper bound. If every edge of loss one in \(F\) qualifies, this extension is double-critical. It is noncomplete because two unmarked vertices of a bin in a bit factor are nonadjacent. Conversely a double-critical extension must give the extra unit on every such edge. \(\square\)

\subsection{Without a join}\label{without-a-join}

\begin{proposition}\label{stmt:8.2}

A connected noncomplete double-critical \(k\)-chromatic graph, \(k\ge3\), exists if and only if some vertex-critical \((k-1)\)-chromatic graph \(F\) has a family \(D\) of at least two distinct proper requests with the following properties.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  No optimum of \(F\) serves \(D\).
\item
  For every \(Q\in D\) and \(z\notin Q\), an optimum of \(F-z\) serves \(D\setminus\{Q\}\).
\item
  For every edge \(xy\) of loss one in \(F\) an optimum of \(F-\{x,y\}\) serves \(D\).
\end{enumerate}

Every such graph arises by adding a stable set with one vertex per request \(Q\), adjacent to \(V(F)\setminus Q\).

\end{proposition}

\emph{Proof.} Choose a maximal stable set \(A\) containing two nonadjacent vertices of a counterexample \(G\). Then \(F=G-A\) has chromatic number \(k-1\) by vertex-criticality and (1). Every \(z\in F\) has a neighbor \(a\in A\) by maximality. Restricting a \((k-2)\)-coloring of \(G-\{a,z\}\) to \(F-z\) proves vertex-criticality of \(F\). The neighborhoods of members of \(A\) are nonempty by connectivity and pairwise distinct. Otherwise one vertex could be deleted and restored in its twin\textquotesingle s color. Their complements in \(F\) give the requests. The first property follows from \(\chi(G)=k\). For the other two, restrict the corresponding deletion coloring. The surviving old vertices already use all \(k-2\) colors.

Conversely the first property forces exactly one extra color. The next two supply all required deletion colorings except on old edges already saving two. On those edges give the added set one fresh color. The base is connected by vertex-criticality, and every added vertex meets it. The added set has size at least two. \(\square\)

\subsection{A restriction on the base}\label{a-restriction-on-the-base}

Let \(t=\chi(F)\) in Proposition 8.2. Draw an arrow \(z\to w\) when every optimum of \(F-z\) has a class meeting \(N_F(z)\) in exactly \(\{w\}\).

\begin{lemma}\label{stmt:8.3}

For each \(Q\in D\) put \(S=V(F)\setminus Q\). For every \(z\in S\) there is an optimum of \(F-z\) in which each class meets \(S\cap N_F(z)\). Thus \(F[S]\) has minimum degree at least \(t-1\) and \(S\) is closed under arrows. Strong connectivity of the arrow digraph rules out \(F\).

\end{lemma}

\emph{Proof.} In an optimal coloring after deleting both ends of a double-critical edge, every class contains a common neighbor of the ends {[}8, Corollary 3.1{]}. Indeed, if one class did not, discard its color, restore the two ends in separate fresh colors and assign each vertex of that class to an end it misses. This would improve the original chromatic number.

Apply this to the edge from the new vertex for \(Q\) to \(z\). Every common neighbor belongs to \(F\) since the new set is stable. The restriction to \(F-z\) uses all \(t-1\) colors. The assertion about classes follows, and with it the degree and closure assertions. Strong connectivity would force all nonempty \(S\) to be the whole vertex set, contrary to distinctness. \(\square\)

For example, put \(r=t-1\ge2\) and \(n=ar+1\) with \(a\ge2\). Join vertices of an \(n\)-cycle at cyclic distance at most \(r-1\). A stable set has size at most \(a\) since the cyclic gaps between its vertices are at least \(r\). After deleting a vertex, the remaining \(ar\) vertices in cyclic order starting at its successor admit the periodic coloring with \(r\) colors. Thus the graph is vertex-critical of chromatic number \(t\). Every \(r\) consecutive vertices of this linear order form a clique, forcing the coloring up to permutation. The other occurrences of the successor\textquotesingle s color are at forward distances \(1+ir\), \(1\le i<a\), hence at distance at least \(r\) in either direction. There is an arrow to the successor at each vertex. The directed cycle excludes all these bases.

\begin{remark}\label{stmt:8.4}

A finite check of the same criterion excludes all circulant bases on \(5\) through \(17\) vertices with \(t=5\) or \(6\). Among \(1{,}012\) distance sets, \(92\) and \(60\) give vertex-critical bases of these respective chromatic numbers, before identifying isomorphic graphs. Appendix B explains the exclusions. The size restriction is on the base only. This calculation is independent of both main proofs.

\end{remark}

Let \(\kappa\) be the least chromatic number of a connected noncomplete double-critical graph. Proposition 8.2 expresses \(\kappa\) as one plus the minimum chromatic number of a base satisfying its three conditions. Lemma 1.3 shows that the conjecture at a given chromatic number holds exactly below \(\kappa\). Combining the known five-color theorem {[}10, 17{]} with Theorem 1.1 gives

\[
6\le\kappa\le 10\cdot2^{100}\cdot3^{95}+1.
\]

The value of \(\kappa\) remains undetermined. The construction does not decide the general clique-minor question or whether an interior Tihany split can fail.

\appendix

\section{The explicit chromatic number}\label{the-explicit-chromatic-number}

Take no marks, \(h=3\) and \(d=96\). From (6) and Section 5.2,

\[
\begin{gathered}
p=3^{95},\qquad 2^{150}<p<2^{151},\qquad s<t<2^{154},\\
f=579,\qquad q=480,\qquad D=2^{21},\qquad M=393216,\\
m=2D^2M<2^{62},\qquad P=fm<2^{72},\qquad n=3pm<2^{215}.
\end{gathered}
\]

In particular \(p/3<p-h\), \(q-h>200\), \(2h<10p\), \(2P<3p\) and \(n\ge4t\). Each failure bound is below \(1/16\).

\begin{itemize}
\tightlist
\item
  In (8) use \(nsP<2^{442}\) and \(mP/(2p)<2^{-17}\), giving less than \(2^{442-17\cdot32}\).
\item
  In (9) use \(200P/(2p)<2^{-71}\), giving less than \(2^{215\cdot200-71\cdot640}\).
\item
  In (11) use \(1+sP<2^{228}\). The positive terms of the natural logarithm sum to less than \((2280+2000)p\), while \(3pM/200>5800p\).
\item
  In (12) the bracket is less than \(2^{155+228+480-7\cdot277/2}<2^{-106}\) since \(12^2>2^7\). Even the infinite geometric sum multiplied by \(P\) is less than \(2^{72-105}\).
\end{itemize}

For each target Lemma 4.2 allows \(s_0=n+3<2^{216}\) and \(b=4P+12\), so \(b+4<2^{75}\). Thus (4) has \(j\le300\) and \(R\le1+b(6\cdot300+2)<2^{90}\). For \(N=2^{100}\) we have \(L\le Nn^2<2^{530}\) and \(N-2R>700\). The same inequalities with \(L<2^{531}\) hold for \(N+1\). Substitution in (13) gives \(k_\star=10\cdot2^{100}\cdot3^{95}+1<2^{254}\). These are bounds for a finite existence proof. No graph of this order needs to be enumerated.

\section{Testing small bases}\label{testing-small-bases}

On \(\mathbb Z/n\mathbb Z\) a distance set is a subset of \(\{1,\ldots,\lfloor n/2\rfloor\}\). Join pairs whose cyclic distance lies in the set. Summing \(2^{\lfloor n/2\rfloor}\) for \(5\le n\le17\) gives \(1{,}012\) choices. Translation reduces vertex-criticality to testing \(\chi(F-0)=\chi(F)-1\).

To enumerate colorings on a remaining set \(U\), choose the least vertex and try every stable class containing it, then recur on the complement with one fewer color. Every partition has exactly one such first class. A branch with \(j\) remaining colors is impossible if \(|U|>j\alpha(F)\), where \(\alpha(F)\) is the largest stable set size.

For each vertex-critical base of interest first apply the arrow test of Lemma 8.3. For the survivors enumerate the possible neighborhoods \(S\) up to translation. Each \(S\) is nonempty since each request is proper. Also \(S\ne V(F)\), since the empty request would have to be served when a different added vertex and one of its neighbors are deleted. Require the class condition of Lemma 8.3 at each \(z\in S\). Also require that after deletion of each edge of loss one, some optimum serve \(V(F)\setminus S\).

Two choices remain, both on \(15\) vertices, with distance sets \(\{1,3,4,5\}\) and \(\{2,5,6,7\}\). Each leaves \(618\) neighborhoods after restoring translates. For an edge deletion, each optimal partition gives one list of requests it serves. Intersect the candidate family successively with each possible list, branching over partitions. Discard any intersection served by an optimum of \(F\), since the same optimum serves every subfamily. This retains every possible solution along some branch by Proposition 8.2. Use the edge \(\{0,5\}\) and its translates by \(1,2\) in the first case and \(2,4\) in the second. No intersection survives.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(\chi(F)\) & Critical bases & Arrows & Neighborhoods & Joint tests \\
\midrule
\(5\) & 92 & 64 & 28 & 0 \\
\(6\) & 60 & 26 & 32 & 2 \\
\bottomrule
\end{tabular}
\end{center}

The last three columns count exclusions at the first applicable test. These figures concern the selected circulant bases only.

\end{document}